\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\val}{\operatorname{val}_3}
\title{Deterministic Hardness of Zero Testing for Equal-Sided Geometric Hyperdeterminants}
\author{Luke}
\date{27 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that testing whether the geometric hyperdeterminant of an
equal-sided three-factor tensor vanishes is NP-hard under deterministic
polynomial-time many-one reductions. The reduction maps a nonempty list
of positive binary Subset Sum weights and a nonnegative target to a
tensor with strictly positive integer entries of
polynomial bit length and one geometric singular triple per subset-sum
solution. A diagonal term and a rank-one term encode the solutions as
sign vectors. An explicit alternating perturbation preserves these
triples, and a $3$-adic valuation argument rules out all others.
Every singular triple is rational and is an ordinary double point of
the corresponding hyperplane section of the Segre variety. Counting
the triples and computing the local multiplicity of the geometric
hyperdeterminant are both $\#\mathsf P$-hard under parsimonious
reductions. For the positive tensors produced from 3-CNF formulas,
varying only the last diagonal entry gives a nonzero polynomial
whose order at zero equals the number of satisfying assignments.
\end{abstract}

\section{Introduction}

The geometric hyperdeterminant defines the dual hypersurface of a
Segre variety whenever the format satisfies the polygon inequalities
\cite{wz}. For a three-factor tensor in such a format, vanishing is
equivalent to the existence of a geometric singular triple of the
trilinear form $F(A,X,Y)$. This is a point $([A],[X],[Y])$ over an
algebraic closure of the coefficient field, with three nonzero vectors
and all three contractions $F(-,X,Y)$, $F(A,-,Y)$ and $F(A,X,-)$ zero.
For algebraic entries one may work over $\overline{\mathbb Q}$.
In particular, rational inputs give the same zero test over
$\overline{\mathbb Q}$ and $\mathbb C$. We count distinct projective triples.

Hillar and Lim posed geometric zero testing for Gaussian rational
inputs \cite[Conjecture~13.1(i)]{hl}. We address this question including
its equal-sided specialization in part (v). Narayanan proved randomized
hardness for fixed orders at least four using boundary formats
\cite[Theorem~1]{nar}. Our cubes answer both format questions
in \cite[\S1.6]{nar}, since $r<2r-1$ for $r>1$.
Majumdar studies real contacts in unrestricted three-factor formats
\cite[Theorem~4.3]{maj}. The zero-slice construction there imposes
neither equal sides nor the polygon inequalities.

This paper revises the equal-sided manuscript \cite{earlier}. The
unified manuscript \cite{unified} also contains the reduction and
a local branch argument. Here we remove the dependence of the
perturbation exponent on the input heights and give a Lean verification
of the reduction, local order and initial form. Corollary~\ref{cor:last-entry}
recovers the count from the order along one fixed coordinate line.
The companion
\cite{companion} treats $(2d-1)\times d\times d$ and
$(2d-2)\times d\times d$ deterministically and gives a one-sided
randomized reduction for growing even cubes.

Here a direct construction gives a deterministic reduction in
equal-sided format. The output coordinates are ordinary binary
integers. The singular triples are all represented by sign vectors
before an optional basis change, so the reduction preserves the
whole count as well as existence.

\begin{theorem}[Count-preserving reduction]\label{thm:main}
There is a deterministic polynomial-time map from Subset Sum instances
with $m\ge1$ indexed positive binary weights and nonnegative binary target
to explicit integer tensors of format $r\times r\times r$, $r=2m+1$.
We count subsets of indices, including when weights coincide.

Each tensor has as many distinct geometric singular triples as its
input has solutions, and every such triple is rational. The entries
can be made strictly positive with polynomial bit length.
\end{theorem}

\section{Encoding the source solutions}

We encode Subset Sum as a signed equation with $3$-adic unit
coefficients and target. A $3$-adic unit is a nonzero rational
number with valuation zero at $3$.
Let $w_0,\ldots,w_{m-1}>0$ be the weights, with $m\ge1$ and target
$U\ge0$. Set $M=1+U+\sum_i w_i$. For $0\le i<m$ introduce
the pair $\alpha_{2i}=M3^i$, $\alpha_{2i+1}=M3^i+w_i$. Set the target
$T=M\sum_i 3^i+U$. A selection attains $T$ exactly when it selects
one label per pair and the indices of the upper choices solve the
input. The sum of the low parts is less than $M$. In the remaining
ternary sum the digit counts are at most two, so equality forces each
digit to be one.

Append the label $\alpha_{2m}=h=1+T+\sum_{i<2m}\alpha_i$ and replace
the target by $T+h$. A matching subset must use $h$, and therefore
has cardinality $k=m+1$. There are now $r=2m+1$ labels indexed
from $0$ through $2m$. Choose $P=3(r+1)$ and set
\[
  W_i=P\alpha_i+1,\qquad
  S=2\bigl(P(T+h)+k\bigr)-\sum_i W_i .
\]
A sign vector $\sigma\in\{-1,1\}^r$ solves $\sum_i W_i\sigma_i=S$
if and only if its positive set $I$ satisfies
$P(\sum_{i\in I}\alpha_i-T-h)=k-|I|$. Because $|k-|I||<P$, this
requires both the prescribed sum and cardinality. Thus there is a
bijection with the original solutions. Every $W_i$ and $S$ is $1$
modulo $3$, the latter since $2k-r=1$. In fact $S=P(3T+1)+1>0$.
All these integers have polynomial bit length.

For the sign encoding alone, even side $2m+2$ is possible. Append
$h'=1+(T+h)+\sum_i\alpha_i$, add it to the target and increase $k$
by one. Recompute $P$ with the new side. Then $S=P(3T+1+h')+2$
is still a unit, but now $S\equiv2\pmod3$. In particular the later
odd-side tangent test $e_j-\sigma$ would require replacement by
$S e_j-W_j\sigma$. Throughout the rest of this paper we use odd sides.

\section{Constructing the tensor}

Let $\ell_i=W_i/S$ and $L(Z)=\sum_i\ell_i Z_i$.
Put $\Lambda=(3r-3)^2$ and set $w(i,j,k)=\Lambda-(i+j+k)^2$.
Use the alternating form $H$ with coefficients
\[
 H_{ijk} =
 \begin{cases}
 \operatorname{sgn}(i,j,k)\,3^{w(i,j,k)}
       &\text{if the indices are distinct},\\
 0 &\text{otherwise},
 \end{cases}
\]
where the sign is the parity of the permutation from the increasing
order to $(i,j,k)$. Set
\begin{equation}\label{eq:R}
 R=2\Lambda+1 .
\end{equation}
Define
\begin{equation}\label{eq:tensor}
 F(A,X,Y)=\sum_i\ell_i A_iX_iY_i
          -L(A)L(X)L(Y)+3^R H(A,X,Y).
\end{equation}
The output is the coefficient array of $S^3 F$. Its entries are
integers. If $b$ is the original input bit length, the encoding
above gives $\log(S+\sum_i W_i)=O(b+m)$, so each entry has
$O(r^2+b)$ bits for the indicated choice of $R$. There are $r^3$
entries. Integer powers of $3$ are computed with polynomial bit
complexity. Scaling $F$ by $S^3$ preserves every singular triple.

Each sign vector with $L(\sigma)=1$ gives a singular triple
$([\sigma],[\sigma],[\sigma])$ of $F$. The first two terms cancel
in every contraction, and every contraction of $H$ at two copies
of $\sigma$ vanishes by alternation. These triples are distinct,
since any projectively equal sign vectors differ by a common sign
and only one of them can have $L=1$.

\section{Excluding other singular triples}

First consider a singular triple with algebraic coordinates.
Embed the number field generated by its coordinates into
$\overline{\mathbb Q}_3$. We use
$\val(3)=1$ and $\val(0)=+\infty$. Scale each vector so its
smallest coordinate valuation is zero. All coordinates are then
integral in the valuation ring. For each $i$, the contraction
equations imply
\begin{equation}\label{eq:pair}
 A_iX_i\equiv L(A)L(X),\quad
 A_iY_i\equiv L(A)L(Y),\quad
 X_iY_i\equiv L(X)L(Y)\pmod{3^R}.
\end{equation}
Here congruence means the difference has valuation at least $R$.
These follow because all $\ell_i$ are units and all coefficients
of $H$ are integral.

\paragraph{The linear form values are units.}
If all three pair products of linear form values have valuation
less than $R$, then \eqref{eq:pair} gives exact equality of pair
valuations at every coordinate. Subtracting pairs of equations
shows $\val(A_i)=\val(L(A))$ for every $i$, and analogously for
$X,Y$. As each coordinate minimum is zero, all three linear form
values are units.

In this case rescale by units so that $L(A)=L(X)=L(Y)=1$.
Choose $\sigma_i\in\{1,-1\}$ so that $A_i+\sigma_i$ is a unit.
This is possible since the two choices differ by $2$, a unit.
We show by induction that all three vectors agree with $\sigma$
modulo $3^n$ for every $n\ge0$. At $n=0$ this is integrality.
If the assertion holds at $n$, every alternating contraction
vanishes modulo $3^n$ because its two arguments agree modulo $3^n$.
As $R\ge1$, the three coordinate pair products are therefore
$1$ modulo $3^{n+1}$. Multiplying the first two products and
dividing by the third gives $A_i^2\equiv1$ to this precision.
Cancelling the unit $A_i+\sigma_i$ gives
$A_i\equiv\sigma_i$ and the pair products give the same congruence
for $X_i,Y_i$. This proves the induction. Separation now gives
$A=X=Y=\sigma$, hence $L(\sigma)=1$ exactly.

\paragraph{At least one pair product has valuation at least $R$.}
Order the modes by linear form valuations
$\val(L(A))\le\val(L(X))\le\val(L(Y))$. If
$\val(L(A)L(X))<R$ while $\val(L(X)L(Y))\ge R$, take an index
where $Y_i$ is a unit. Equation \eqref{eq:pair} first gives
$\val(X_i)\ge R$, then gives the contradiction
$\val(A_iX_i)=\val(L(A)L(X))<R$. Thus all three pair products
of linear form values have valuation at least $R$. By
\eqref{eq:pair}, each same-index pair product does also.
In particular,
\begin{equation}\label{eq:diag}
\val(A_i X_i Y_i)\ \ge\ 3R/2.
\end{equation}
Let the low support of each vector be the indices with
coordinate valuation at most $\Lambda$. The three supports are
nonempty and pairwise disjoint since $2\Lambda<R$.

Let $\mu$ be the least valuation of a nonzero term of
$3^R H(A,X,Y)$. There is a term using a unit in each mode,
since their indices are distinct. Thus $R\le\mu\le R+\Lambda$.
Each minimizing index lies in its mode's low support.
The minimizing index triples form a chain in the coordinatewise
order. Indeed, for incomparable minimizers $u,v$, the
coordinatewise minimum and maximum belong to the Cartesian
product of the low supports, so still have distinct indices.
Replacing $u,v$ by this pair preserves the sum of the coordinate
valuations while strictly decreasing the sum of weights:
\[
w(u)+w(v)>w(\min(u,v))+w(\max(u,v)).
\]
This follows by expanding the squares, since both the total
positive and total negative coordinate differences between $u$
and $v$ are nonzero. The strict inequality contradicts minimality.

The following lemma isolates the combinatorial step, including the
choice of a contraction with only one leading term.
\begin{lemma}
On a nonempty finite subset of $\mathbb Z^n$ closed under coordinatewise
minimum and maximum, $n>0$, let
$f(x)=\sum_i c_i(x_i)-D(\sum_i x_i)^2$ for arbitrary integer costs
and a positive integer $D$. Some minimizer has a coordinate value
shared by no other minimizer in that coordinate.
\end{lemma}
\begin{proof}
The preceding exchange applies verbatim. The separable terms cancel
and the strict gap is multiplied by $D$. Order the resulting chain by
coordinate sum. For a singleton use any coordinate. Otherwise any
coordinate increasing between the first two elements isolates the first.
\end{proof}
Here take the product of low supports, clear the finitely many
rational valuations by a common denominator $D$, and use the scaled
coordinate valuations as costs. Dropping $D(R+\Lambda)$ does not
affect minimizers.

For any mode, say $A$, the contraction at a unit coordinate
$A_i$ forces $\val(L(X)L(Y))\ge\mu$. Its diagonal term
has valuation at least $2R>\mu$, as $X_i$ and $Y_i$ each
have valuation at least $R$. Its alternating terms have
valuation at least $\mu$. If $\val(L(X)L(Y))=\mu$, every
unit index $i$ of $A$ must occur in a minimizing triple
to cancel the rank-one term $\ell_i L(X)L(Y)$. Only the
largest unit index can occur. Replacing a smaller unit
index of a minimizer by the larger one retains distinct
indices and strictly decreases the weight. Thus $A$ has
exactly one unit coordinate, making $L(A)$ a unit. The
two other pair products of linear form values have valuation
at least $\mu$ by the same contraction argument, which
would give $\val(L(X)L(Y))\ge2\mu>\mu$. We conclude
that all three pair products have valuation strictly above $\mu$.

Choose the coordinate and minimizing triple supplied by the lemma.
In the corresponding contraction multiplied
by its own nonzero coordinate, the alternating part has a
unique term of valuation $\mu$. The diagonal part has valuation
at least $3R/2>\mu$ by \eqref{eq:diag} and \eqref{eq:R}.
The rank-one part also has valuation above $\mu$ by the pair
value bound. The contraction cannot vanish. This rules out
the entire second case. The strictly positive form of the output
in Theorem~\ref{thm:main} follows by the basis change below.

\paragraph{Arbitrary fields of characteristic zero.}
Let the coordinates of a singular triple now lie in any field of
characteristic zero. The contraction equations are defined over
$\mathbb Q$. For each factor $z$ and index $j$, consider the three
rational polynomial tests
\[
  z_j,\qquad z_j-L(z),\qquad z_j+L(z).
\]
For every test $h$ that is nonzero at the given triple, adjoin an
auxiliary variable $w_h$ and the equation $w_h h=1$. The augmented
system has a solution in the given field, so the ideal it generates
is proper. The Nullstellensatz gives a solution over
$\overline{\mathbb Q}$. Each factor remains nonzero, and every test
vanishing at this specialization already vanished at the original
point. The algebraic case gives a common sign vector $\sigma$ with
$L(\sigma)=1$ and $z_j=\sigma_j L(z)$ at the specialization.
The same equalities therefore hold for the original three factors.
Each $L(z)$ is nonzero since the factor is nonzero. This proves that
no additional projective classes appear, in particular over $\mathbb C$.

\paragraph{Formal verification.}
The Lean 4 theorem \texttt{Staircase.reduction} constructs a
bijection between the indexed Subset Sum solutions and the projective
singular triples of the explicit integer array $S^3F$ for $r=2m+1$.
It holds over every field of characteristic zero. After the specialization
above, the proof adjoins the finitely many algebraic coordinates
to $\mathbb Q$, chooses a prime above $3$ in the ring of integers and
localizes there. It uses integer valuations truncated above the relevant
range, so zero coordinates require no subtraction of infinite values.
It verifies the encoding, contraction equations, exclusion argument and
quotient by three independent nonzero scalings. The second theorem,
\texttt{Staircase.entry\_bound}, bounds each absolute entry of this
array by $2^E$, where $E=21(n+2m+4)+6(6m)^2+28$, when all input
integers are bounded by $2^n$. The positive version is formalized separately below.
The interpretation of the cost model in terms of bit operations
and the deductions about complexity classes remain informal.
Section~5 proves the local order identity for the 3-CNF reduction in Lean.

\section{Consequences}

\begin{corollary}[Decision and exact counting]\label{cor:complexity}
Geometric hyperdeterminant zero testing for equal-sided three-factor
integer tensors is NP-hard under deterministic polynomial-time
many-one reductions. Counting their distinct geometric singular
triples is $\#\mathsf P$-hard under parsimonious reductions,
on instances with a finite singular locus consisting of rational
points. Both statements hold for strictly positive integer entries.
\end{corollary}

The geometric hyperdeterminant vanishes exactly when the
singular locus is nonempty, since the equal-sided format
satisfies the Segre dual hypersurface criterion \cite{wz}.

The formalization checks the tangency condition on the parametrization.
Write $z$ for the three vectors and $d$ for three arbitrary directions.
Over any field of characteristic zero, \texttt{segre\_contact} proves
that all contractions vanish at $z$ exactly when
\[
  \forall d\ \exists a\ \forall t,\qquad
  F(z+t d)=t^2(a+t F(d)).
\]
Indeed, the linear coefficient is the sum of the three contractions
against the respective directions. Varying one factor at a time
recovers each contraction. The Lean theorem \texttt{sat\_contact}
identifies satisfiability with existence of such a triple with all
three vectors nonzero for the positive tensor below. The argument below constructs a prime equation for the closure of
this contact locus in the formats used here.

The Lean theorem \texttt{Segre.incidence} gives a single projective
witness for this condition over any field. For an index triple $x$,
write $x[i:k]$ for replacement of coordinate $i$ by $k$. Seek a
nonzero array $p$ satisfying, for all admissible indices,
\[
 p_a p_x=p_{a[i:x_i]}p_{x[i:a_i]},\qquad
 \sum_{x_i=j} T_x p_{x[i:k]}=0 .
\]
Choosing any $a$ with $p_a\ne 0$, two applications of the first
identity recover the three factors, dividing only by $p_a$.
The second identity tests each contraction multiplied by each
coordinate of the omitted factor. The theorem \texttt{Segre.specialize}
also proves persistence of contact for an array over a valuation ring
under any homomorphism to a field, given contact over its fraction
field. Each factor can be scaled to integral coordinates with one
coordinate equal to one.

Over an algebraically closed field $k$, the theorem
\texttt{Segre.closed} proves that the contact locus $D$ equals
$V(I(D))$. The formalization allows arbitrary coordinates outside
the index box, which the contact equations ignore.
For $T$ in this closure, evaluate the coefficient polynomial ring
in the product of copies of $k$ indexed by $D$. The kernel lies
in the evaluation ideal at $T$. Choose a prime of the product
contracting inside that ideal by localizing the product at the image
of the complement of the evaluation ideal. This multiplicative set
excludes zero by the kernel inclusion. Pass to the fraction field of
the prime quotient. Witnesses chosen pointwise survive this passage because
their coordinates in each mode generate the unit ideal, using
pointwise inverses at a chosen nonzero coordinate.
The map from the polynomial ring extends to the localization at
$T$. A valuation ring dominating the image of this local ring
\cite[Tag 00IA]{stacks} now specializes the witness to
one for $T$ over a residue field extension. The Nullstellensatz
descends it to $k$ by adjoining inverses for nonzero coordinates.
The theorem \texttt{Segre.sat\_dual} applies this closure equality
to the reduction over every algebraically closed field of characteristic
zero, including $\mathbb C$. We next show why one equation suffices.

The formalization also verifies irreducibility by polynomial paths.
Given two contacts, choose a linear functional $l_i$ in each mode
nonzero on both factor vectors, and normalize both vectors to have
value one. Interpolate the vectors and tensors linearly to obtain
$z(t)$ and $T(t)$. Suppressing $t$, let $r_i$ be the contraction
of $T$ against the other two factors of $z$. Replace $T$ by
\[
 T-\sum_{i=0}^2 l_0\otimes\cdots\otimes r_i\otimes\cdots\otimes l_2
   +2T(z)\,l_0\otimes l_1\otimes l_2 ,
\]
where the summand replaces just the $i$th factor by $r_i$.
Each contraction vanishes since $l_i(z_i)=1$ and $r_i(z_i)=T(z)$.
Both endpoints are unchanged. The theorem \texttt{Segre.path}
verifies this construction. Over an infinite field, if two polynomials
each fail to vanish somewhere on the locus, their restrictions to a
path joining those points have nonzero product. Thus the vanishing
ideal is prime for a nonempty index set (\texttt{Segre.prime}).
For side $2m+1$ over any algebraically closed field of characteristic
zero, the signed construction
with all weights two and target one lies outside the closed locus,
so its ideal is nonzero (\texttt{Segre.nonzero}).

\paragraph{A single equation.}
The theorem \texttt{Segre.dense} proves density after forgetting
the coefficient at $o=(0,0,0)$. Take the array $A$ equal to one
on permutations of $(0,j,j)$ and zero elsewhere, and prescribe an
arbitrary direction $U$. For $j\ne0$ in the index set let $a_i(j)$
be the entry of $U$ with $j$ in mode $i$ and zeros elsewhere. Set
\[
 w_i(0)=0,\qquad
 w_i(j)=\tfrac12(a_i(j)-a_{i+1}(j)-a_{i+2}(j)).
\]
Use the preceding correction on $A+tU$ with $z_i=e_0+t w_i$ and
$l_i=e_0^*$. At $j\ne0$ the contraction in mode $i$ has linear
coefficient $w_{i+1}(j)+w_{i+2}(j)+a_i(j)=0$ and zero constant
term. Hence outside $o$ the corrected entries are $A+tV(t)$
with $V(0)=U$ there. Off the index box the correction is zero.

If a polynomial $f$ in the retained entries vanishes on the locus,
write $Q(t,Y)=f(A+tY)$ on those entries. For every $U$ the path
above gives $Q(t,V(t))=0$ identically since the field is infinite.
Thus $Q(0,Y)=0$. If $Q$ were nonzero, division by $t$ would preserve
all these identities and lower its degree. Iteration gives $Q=0$,
and evaluation at $t=1$ gives $f=0$.

Now view the prime ideal as an ideal in one variable, the coefficient
at $o$, over the polynomial ring in the remaining entries. Choose a
nonzero element of least degree in that variable and a prime factor
$p$ belonging to the ideal. By density this degree is positive.
For any nonzero member $q$, multiply by the leading coefficient of
$p$ and subtract a monomial multiple of $p$ to cancel the leading
term. Induction gives divisibility by $p$, since $p$ cannot divide
its leading coefficient. This proves that $p$ generates the ideal
(\texttt{dual\_equation}). The theorem \texttt{sat\_equation}
uses one such prime equation for all formulas of fixed input dimensions.
The proof establishes existence and does not compute its coefficients.

\paragraph{The finite equation.}
Let $A$ be the polynomial ring on the finite box and write the larger
ring as $A[Z]$. Setting all outside variables $Z$ to zero in $p$ gives
$p_0$ still vanishing on $D$, since contact ignores these coordinates.
Thus $p\mid p_0$. Extending a tensor without contact by zeros gives
$p_0\ne0$ by closedness. Additivity of degree in each outside variable
forces $p\in A$. Specializing divisibility identities at $Z=0$ shows
that $p$ generates the finite vanishing ideal as well. Scaling preserves
contact, so over the infinite field every homogeneous component of $p$
vanishes on $D$. Divisibility by $p$ rules out any nonzero component of
smaller degree. Thus $p$ is homogeneous. Single-factor variations span
the tangent space of the Segre cone at a nonzero decomposable tensor,
so the contraction equations express tangency. Hence $p$ is the reduced
geometric hyperdeterminant up to scalar. Its symbolic expansion uses
only directions in the finite box.

Counting binary Subset Sum is $\#\mathsf P$-hard under
parsimonious reductions. Reduce from counting satisfying assignments
of a 3-CNF formula \cite[Theorems~6--7]{trev}. In the circuit reduction,
impose the equivalence defining each gate. Every input has a unique
extension to the gate values. Require the output wire to be true by
repeating its positive literal three times in a final clause. This
retains exactly the accepting inputs. Repeat literals in any other
short nonempty clause to give it three slots. A formula containing
an empty clause can be replaced by a fixed contradiction.
Use decimal digits starting at the units place, variables first and
clauses second.
For each variable make two indexed items, one per truth value, with
a one in its variable digit and the number of literal occurrences it
satisfies in each clause digit. For each clause add two slack items
worth one and two in that digit alone. Target one in each variable
digit and four in each clause digit. Even selecting everything gives
at most six per clause, so there is no carry. Each assignment gives
a unique slack choice precisely when every clause has at least one
true literal. The construction has polynomial binary length.

\paragraph{Strict positivity.}
For $m\ge1$, $\alpha_0=M$ gives $W_0=PM+1$, and $T\ge M$.
Consequently $S=P(3T+1)+1>W_0>0$, so the diagonal entry
$S^2W_0-W_0^3$ is a positive integer. Take $M_0=2^E$ with
$E$ as above and $B=8M_0+1$. In each mode use the basis
$e_j+B e_0$ for all $j$. On vectors the change sends $v$ to
$v+B(\sum_j v_j)e_0$ and the inverse replaces $B$ by
$-B/(1+B)$. The leading term of each transformed entry is at
least $B^3$ and the other seven terms together have magnitude at
most $M_0(3B^2+3B+1)<B^3$. The absolute entries are bounded by
$M_0(B+1)^3\le 2^{4E+12}$. Since the three maps are invertible,
testing each contraction against all vectors gives equivalent
equations after the change. The maps commute with independent
rescalings and hence preserve projective counts.
The Lean theorem \texttt{Staircase.positive\_reduction}
checks the side length, strict positivity, this entry bound and
the bijection for the transformed array.

\paragraph{Cost of producing the array.}
Choose $n$ to be the maximum binary length of an input integer,
with at least one bit for zero, and put $N=2m+n+2$.
In Lean, \texttt{Staircase.Time.\allowbreak uniform\_output} gives a
single integer expression computing any entry of the positive array.
Its instructions are constants, input and index reads, halving by
floor division, addition, subtraction, multiplication, comparison,
bounded sums and powers with polynomially bounded nonnegative
exponents. Reads first truncate negative addresses to zero and return
zero at indices at least $m$. Exponents also use truncation at zero.
Both branches of a comparison are charged. Powers use repeated
multiplication. A structural bound $L$ on the expression bounds
its arithmetic steps and the binary magnitude exponents of its
values. For each entry with $s$ steps the model charges
$(s+2)(N+L+2)^2$. The theorem proves that the sum of these charges
over all $(2m+1)^3$ entries is bounded by $N^k$ for a fixed $k$.
The quadratic allowance covers schoolbook multiplication on padded
words and a scan of the $m$ input weights of at most $n$ bits each.
These operations give a polynomial bit algorithm since $N$ is
linear in the input length or smaller. The Lean proof uses the
displayed cost convention without formalizing a machine simulation.

For a 3-CNF formula with $v>0$ explicit variables and $c$ clauses,
the Lean theorem \texttt{Staircase.\allowbreak CNF.\allowbreak parsimonious} composes the
decimal encoding with the positive construction. For this composition,
use the fixed padding $n=4(v+c)$ in both stages, since
$10^{v+c}<2^{4(v+c)}$. This choice enters $B$. The first expression
receives $v$ in register $u$, a list of $3v$ zeros followed by $3c$
literal codes, and a requested output position $q$ in each coordinate
of $x$. Codes $2i,2i+1$ encode false and true for variable $i$.
Positions $0\le q<2(v+c)$ return the weights, with those same indices
for the truth choices and $2(v+j),2(v+j)+1$ for slack one and two
of clause $j$, starting at zero. Position $2(v+c)$ returns the target.
The second stage uses $m=2(v+c)$, giving side $4(v+c)+1$.
Repeated literals count separately and unused variables
retain both choices. The theorem \texttt{decision\_count} proves
the satisfiability criterion, finiteness of the projective set and
equality of the two counts. The theorem \texttt{uniform\_sat} gives
two fixed expressions, one producing the weights and target as above
and one producing the dense tensor from those integers. Their combined
charge is at most $(10(v+c)+2)^k$
for a fixed $k$. The complexity deductions use the standard hardness
of 3-SAT and its counting version as external results.

The hard tensors are cyclically symmetric because $H$ is alternating
and a cyclic permutation of the three factors has positive sign.
The same basis change in each factor preserves this symmetry.
The theorem \texttt{sat\_cyclic} verifies the equality entry by entry
for the positive 3-CNF output.

\paragraph{Ordinary double points.}
At a surviving $\sigma$, use the three affine
charts $L=1$, with tangent space $\ker L$ in each mode.
The symmetric form $B(u,v)=\sum_i\ell_i\sigma_i u_i v_i$
is perfect modulo $3$ on $\ker L$. On the whole coordinate
space it is diagonal and nonsingular, and $\sigma$ is
orthogonal to $\ker L$ with $B(\sigma,\sigma)=1$.
The chart Hessian modulo $3$ is the tensor product of
this restricted form and the $3\times3$ matrix with zeros
on its diagonal and ones off its diagonal. The latter
has determinant $2$. The perturbation vanishes modulo
$3$, so the chart Hessian is nonsingular.

The Lean theorem \texttt{chart\_hessian} verifies the triviality
of the radical in characteristic three directly from the integer array.
Here $W_j=S=1$ in the residue field and $L$ is the coordinate sum.
For a tangent triple $u$, test the Hessian in mode $i$ against
$e_j-\sigma$. Since each component of $u$ has sum zero, the result
is $\sigma_j(u_{i+1,j}+u_{i+2,j})$, with modes indexed cyclically.
Vanishing of all three pair sums forces each component to vanish.

The Lean theorem \texttt{chart\_hessian\_zero} lifts this calculation
to any field of characteristic zero. Let $D_i(u)$ be the $i$th block
of the ambient Hessian of $S^3F$ at the sign triple applied to $u$.
Use the square integer system with three extra unknowns $a_i$,
\[
  W\cdot u_i=0,\qquad D_i(u)=a_i W \quad (i=0,1,2).
\]
Modulo three the preceding calculation gives $u=0$, hence $a=0$
since $W\cdot\sigma=S$ is a unit. Thus the determinant is nonzero
in characteristic zero. A vector in the chart radical solves this
system by testing against $S e_j-W_j\sigma$ and taking
$a_i=D_i(u)\cdot\sigma/S$. It must therefore vanish.

Consequently each singular
point of the hyperplane section $F=0$ on the Segre variety is an
ordinary double point. The positive basis change is an isomorphism
of the product of projective spaces and preserves this property.
For the positive array, \texttt{positive\_hessian} proves the
corresponding radical statement at every projective singular triple
over any field of characteristic zero. Write $P_B$ for the
basis change on vectors. The proof chooses the common representative
$P_B^{-1}\sigma$ and pulls back the chart by $P_B$. Its tangent
constraint is $W\cdot P_B v=0$. Applying the trilinear change of
variables to each mixed term carries the radical into the radical
already proved trivial for the signed array.

The local algebra step can also be seen directly. Take a local
algebra over the point's field with the same residue field. Suppose
the coordinate differences $x$ generate its maximal ideal $J$ and
satisfy the linear chart constraints and the critical equations.
The change in each restricted first derivative consists of the Hessian
applied to $x$ plus terms in $J^2$. Applying any linear functional on
the algebra modulo $J^2$ therefore gives a tangent vector in the
Hessian radical. All such vectors vanish, so $J=J^2$. Nakayama's
lemma gives $J=0$ and the algebra has dimension one. The Lean theorem
\texttt{local\_dimension} proves this implication for the positive
array. The theorem \texttt{critical\_dimension} applies it to the
polynomial ring in the coordinate differences, localized at the
kernel of evaluation at zero and then divided by the chart constraints
and the changes in the restricted first derivatives. The latter have
zero constant term because the base point is critical. Lean verifies
that this quotient is nonzero, that the coordinate differences generate
its maximal ideal and that every residue class has a scalar representative.

The theorem \texttt{derivative} computes the restricted derivatives
by an exact polynomial identity. Varying just one factor along a
direction $v$ makes the form affine in the line parameter, with
linear coefficient the contraction against $v$. At a singular point
the restricted derivatives thus agree with their changes. For the
positive output of the 3-CNF reduction, \texttt{jacobian\_sum}
chooses one chart representative per projective singular class and
proves that the sum of the dimensions of these local Jacobian
algebras equals the number of satisfying assignments. This includes
the empty sum for an unsatisfiable formula.

Over $\mathbb C$ the multiplicity equality also follows from Dimca's
formula as stated in \cite[Proposition~6.3, (6.5)]{wz}. Each ordinary
double point contributes one. The contact hyperplanes below agree with
the local branch description in \cite{unified}. See also
\cite[\S6.5.4]{schnell} on tangent cones and Milnor numbers.
We compute the order directly over algebraically closed fields of
characteristic zero without using the analytic comparison.

\paragraph{A direct lower bound on multiplicity.}
Let $p$ be the prime equation, $T$ a positive output and $s$ a
common representative of a singular triple. For a perturbation $U$
write $N_s(U)=U(s,s,s)$. The theorem \texttt{positive\_paths}
realizes every $U$ with $N_s(U)=0$ by a polynomial path of contact
tensors $T+tU+O(t^2)$.

Indeed, normalize the chart functional $l$ so that $l(s)=1$.
Write $H_i$ for the $i$th block of the ambient Hessian action at
the triple. The linear map with blocks
$H_i(y)+l(y_i)l$ is injective: pairing with $s$ gives $l(y_i)$
because the original contractions vanish. A kernel vector is
therefore tangent and belongs to the chart radical. By finite
dimensionality the map is surjective. Solve with right hand side
the negative contractions of $U$ at the triple. Pairing with $s$
again shows $l(y_i)=0$. At the factors $s+t y_i$ the contractions
of $T+tU$ now vanish through first order. The polynomial correction
used in the path proof above enforces contact exactly and changes
no first-order term.

For indeterminate directions $Y$, write
$p(T+tY)=t^d Q(t,Y)$ with $Q(0,Y)\ne0$. Substitution of each
path and cancellation of $t^d$ show that $Q(0,Y)$ vanishes on
$N_s(Y)=0$, hence is divisible by $N_s$. Distinct projective
classes yield nonproportional forms: their coefficients are the
coordinates of their Segre images. Thus their product divides
$Q(0,Y)$, whose degree is at most $d$. This gives the lower bound
in \texttt{multiplicity\_lower}. For the 3-CNF output it gives
at least the number of satisfying assignments
(\texttt{sat\_multiplicity\_lower}). We prove the reverse inequality by
specializing a separable pencil.

\paragraph{Distinct parameters in a pencil.}
Let $R$ be a valuation domain with residue field $F$ of characteristic
zero. Suppose $A$ reduces to the positive output and the
reduction of $B$ evaluates nontrivially at every diagonal contact.
Consider parameters $a$ in the maximal ideal for which $A+aB$
has a contact over $R$ with nonzero reduction in each factor.
Two such contacts reducing to the same projective triple force
the parameters to agree (\texttt{pencil\_unique}). Indeed, normalize
both triples in the same affine chart. If the parameters differ,
choose a nonzero difference dividing all parameter and coordinate
differences. Divide the differences of the contact equations by
this element and reduce. Writing $b$ for the resulting parameter
variation and $v_i$ for the tangent variations gives
$H_i(v)+b\bar B_i(s,s)=0$, where mode $i$ is free.
One component equals one by choice of divisor. Pairing with $s$
kills the Hessian terms by contact, so $b\bar B(s,s,s)=0$.
Transversality forces $b=0$, then chart nondegeneracy gives $v=0$,
a contradiction.

For the 3-CNF output, any finite set of such distinct parameters thus
has size at most the assignment count (\texttt{sat\_pencil\_bound}).

\paragraph{A sufficient pencil criterion.}
Suppose moreover that the fraction field $K$ of $R$ is algebraically
closed. Write $T$ for the reduction of $A$ and $\bar B$ for that of
$B$. Let $p$ be the reduced equation over $F$. Assume that
$q\in R[\lambda]$ has unit leading coefficient, is separable over
$K$, and reduces to the nonzero polynomial $p(T+\lambda\bar B)$.
Assume every root $a$ of $q$ in $K$ gives a contact of $A+aB$ over
$K$. Then the local order of $p$ at $T$ is at most the assignment
count (\texttt{pencil\_upper}). Indeed, all roots of $q$ are integral
after dividing the polynomial by its leading coefficient, hence lie
in $R$ by integral closedness. Reducing the factorization shows that
the order at zero of the reduced polynomial counts exactly the
distinct roots reducing to zero (\texttt{specializing\_roots}).
Normalize each contact in each factor using a coordinate of minimal
valuation to obtain an integral lift with live reduction. The preceding
bound applies, and specializing the direction variables to $\bar B$
can only increase the order when the resulting polynomial is nonzero.

\paragraph{Choosing the direction.}
Write $P(\lambda,Y)=p(T+\lambda Y)$, with independent direction
variables $Y$. Its degree in $\lambda$ equals the total degree of
$p$ (\texttt{full\_degree}). Substitution gives the upper bound.
For the lower bound, each coefficient of $\lambda^j$ has degree at
most $j$ in $Y$. Setting $\lambda=1$ and translating $Y$ by $-T$
recovers $p$ without increasing the degree in $Y$.
Choose $\bar B$ where the product of the lowest and highest nonzero
coefficients of $P$ does not vanish. Such a choice exists over the
infinite field $F$. If $\bar B$ evaluated to zero at any diagonal
contact, the path argument above would force the lowest coefficient
to vanish there. Projective rescaling multiplies the evaluation by
a nonzero scalar, so this proves simultaneous transversality
(\texttt{good\_direction}).
Given a coefficient section $F\to R$ and entrywise lifts $A,B$ of
$T,\bar B$, the line polynomial $q=p(A+\lambda B)$ reduces to the
required nonzero polynomial. Its degree is bounded by the total degree
of $p$, and the coefficient at that degree has nonzero residue, so it
is a unit (\texttt{line\_lift}).

\paragraph{Contacts after extending the field.}
Let $K$ be any algebraically closed extension of $F$, and suppose
$p$ generates the vanishing ideal of the contact locus over $F$.
Every zero of $p$ in $K$ has a contact over $K$
(\texttt{contact\_extension}). To see this, take a polynomial $g$
over $K$ vanishing on the contact locus over $K$. Expand its finitely
many coefficients in an $F$-basis of $K$, giving
$g=\sum_j b_j g_j$ with $g_j$ over $F$ and $b_j$ linearly independent
over $F$. Each contact over $F$ remains a contact over $K$, so
each $g_j$ vanishes on the contact locus over $F$. Thus $p$ divides
each $g_j$, and $g$ vanishes at the given zero. Closedness of the
contact locus over $K$ proves the assertion.

Suppose $F$ is algebraically closed, the index set is nonempty and
$p$ is prime. Write $D_K$ for the contact locus over $K$, $J=I_K(D_K)$
for its vanishing ideal and $p_K$ for the image of $p$ over $K$.
The argument above gives $J\subseteq(p_K)$. The contact path argument
shows that $J$ is prime. It is nonzero since otherwise closedness
would give a contact at every tensor over $K$. For tensors over $F$,
descent of the contact equations would then force $p$ to vanish
identically. Choose a nonzero element of $J$ of least total degree.
It is divisible by $p_K$, whose degree is positive. If $p_K\notin J$,
primality puts the quotient in $J$, contradicting minimality.
Thus $J=(p_K)$ and $p_K$ is prime (\texttt{extension\_equation}).

\paragraph{The valuation ring.}
Let $F$ be any algebraically closed field of characteristic zero,
for example $\mathbb C$, and take $K=\overline{F(u)}$. Choose a
valuation ring $R$ of $K$ dominating $F[u]_{(u)}$ by factoring the
inclusion of this local ring through a valuation ring with a local
map \cite[Tag 00IA]{stacks}. The element $u$ is nonzero and reduces to zero.
For any $x\in R$, clear denominators in a polynomial relation over
$F(u)$ and divide the coefficients by their common polynomial factor.
The resulting primitive relation still annihilates $x$ and at least
one coefficient survives evaluation at $u=0$ on $F[u]$. Reduction
on $R$ is modulo its maximal ideal, which contracts to $(u)$ in
$F[u]$. Hence the residue of $x$ is algebraic over $F$.
Since $F$ is algebraically closed, the
residue field identifies with $F$ compatibly with the constants.
These are \texttt{valued\_model} and \texttt{valued\_closure}.

\paragraph{Choosing a separable lift.}
Fix the direction $b=\bar B$ selected above. With independent base
variables $Z$, consider $H=p(Z+\lambda b)$ in $F[Z][\lambda]$.
The substitution $Z\mapsto Z+\lambda b$ fixing $\lambda$ has inverse
$Z\mapsto Z-\lambda b$, so $H$ is prime. Over the fraction field
of $F[Z]$, a nonconstant $H$ is irreducible by Gauss's lemma and
separable in characteristic zero. A nonzero constant is a unit there.
In either case, clearing denominators in a B\'ezout identity gives
\[
  L H + M \partial_\lambda H = d(Z)\ne 0,
  \qquad L,M\in F[Z][\lambda],\quad d\in F[Z].
\]
Each set $T_i+uF$ is infinite in $R$. The nonzero polynomial $d$
depends on only finitely many coordinates, so it cannot vanish on
their entire product. Choose $E_0$ over $F$ with
$d(T+uE_0)\ne0$. The specialized identity proves separability over
$K$ for the lift $A=T+uE_0$, with $B$ the constant lift of $b$
(\texttt{separable\_lift}).

The contact criterion applies at every root of this line polynomial.
Thus \texttt{lifted\_upper} and \texttt{sat\_lift\_criterion} apply
without any further hypothesis on the input formula.
For every number of variables $v>0$ and clauses $c$,
\texttt{sat\_multiplicity} supplies one prime generator $p$ for the
format such that for every 3-CNF formula $D$ of these sizes,
\[
  \operatorname{ord}_{\lambda=0}p(T_D+\lambda Y)
    = \#\{a : a \text{ satisfies }D\}.
\]
Here $Y$ has independent coordinates, so the order is the least
degree of a nonzero homogeneous part after translation by $T_D$.
It is unchanged by multiplying the generator by a nonzero scalar.

\begin{corollary}[Tangent cone at the positive 3-CNF outputs]
Let $\mathcal A_D$ be the set of satisfying assignments of $D$,
$d=|\mathcal A_D|$ and $T_D$ the corresponding positive tensor.
Index the projective contacts by $\mathcal A_D$ using the reduction
and choose diagonal representatives $(s_a,s_a,s_a)$. The initial
form of the prime equation at $T_D$ is
\[
  [\lambda^d]\,p(T_D+\lambda Y)
     = \kappa_D \prod_{a\in\mathcal A_D} Y(s_a,s_a,s_a),
  \qquad \kappa_D\ne 0 .
\]
The factors are pairwise nonproportional. For $d>0$ the tangent
cone is therefore a reduced union of $d$ distinct hyperplanes.
For $d=0$ the product is empty and the initial form is a nonzero
constant.
\end{corollary}

\begin{proof}
The order identity shows that the indicated coefficient is the
first nonzero coefficient. The path argument proves that the product
of the distinct linear forms divides it. This product has degree $d$,
and the coefficient has degree at most $d$ in $Y$. Additivity of
total degree forces the quotient to be a nonzero constant. Rescaling
$s_a$ by $r\ne0$ multiplies its factor by $r^3$, which is absorbed
in the constant. The Lean theorem \texttt{sat\_tangent\_cone} gives
the polynomial identity and its evaluation in every direction.
\end{proof}

\begin{corollary}[Order along one entry]\label{cor:last-entry}
Let $D$ be a 3-CNF formula with $v>0$ variables and $c$ clauses.
Let $T_D$ be its positive tensor of side $r=4(v+c)+1$ and let $J_r$
have a single $1$ at $(r-1,r-1,r-1)$ and zeros elsewhere.
Over any algebraically closed field $F$ of characteristic zero, let
$\Delta_r$ be the reduced geometric hyperdeterminant of format $r\times r\times r$. Then
\[
  g_D(t)=\Delta_r(T_D+tJ_r)\in F[t]\setminus\{0\},
  \qquad \operatorname{ord}_{t=0}g_D(t)=|\mathcal A_D|.
\]
Given only an explicit strictly positive integer tensor $T$ of variable
equal side $r$, computing the order at zero of $\Delta_r(T+tJ_r)$
is $\#\mathsf P$-hard under parsimonious reductions, even with the
promises that $T$ is cyclically symmetric and the line polynomial
is nonzero.
\end{corollary}

\begin{proof}
The forced label $h$ belongs to every solution, so $\sigma_{2m}=1$.
The inverse basis change alters only coordinate zero. Since $2m=r-1>0$,
the representative $s_a=P_B^{-1}\sigma$ satisfies
$J_r(s_a,s_a,s_a)=(s_a)_{2m}^3=1$. In the preceding factorization
take $p=\Delta_r$ and $Y=J_r$. Changing the normalization of $p$
only rescales the nonzero constant. The coefficient of $t^d$ is
$\kappa_D\ne0$, also for the empty product, and every lower coefficient
vanishes. This proves both assertions about $g_D$ (\texttt{sat\_last\_entry}).
The polynomial-time map $D\mapsto T_D$ thus preserves the count and
meets both promises. One may always adjoin a fresh variable forced
true by a clause repeating its positive literal three times.
\end{proof}

The direction $J_r$ works here because the initial form is known.
It cannot serve as the full-degree direction in the upper bound, since
$\Delta_r(J_r)=0$ by contact at $(e_0,e_0,e_0)$.

For clarity, the order $d>0$ at a point on a reduced hypersurface
equals its Hilbert--Samuel multiplicity. In $N$ ambient coordinates the
associated graded ring is $F[Y]/(\operatorname{in}p)$ since initial
forms multiply in the ambient regular local ring. Its Hilbert series
$(1-z^d)/(1-z)^N$ gives multiplicity $d$ after cancelling $1-z$.
We assign zero off the hypersurface.

\begin{corollary}[Local multiplicity]\label{cor:multiplicity}
Computing the multiplicity of the reduced geometric hyperdeterminant
hypersurface at an equal-sided integer tensor, with value zero off the
hypersurface, is $\#\mathsf P$-hard under parsimonious reductions.
This holds on strictly positive integer tensors.
\end{corollary}

\begin{proof}
Apply the positive 3-CNF construction and the order identity above.
The identity includes unsatisfiable formulas, for which the order
is zero. The construction has polynomial bit cost and preserves the
count exactly. The same forced-variable argument as in
Corollary~\ref{cor:last-entry} allows the restriction $v>0$.
\end{proof}

\section{Relation to earlier results}

Integer hard instances also establish the zero-testing hardness
over the Gaussian rationals in \cite[Conjecture~13.1(i)]{hl},
including the equal-sided restriction of (i) in (v). Our counts concern
distinct geometric singular triples, local multiplicity and order
along one coordinate line. Magnitude evaluation on Boolean inputs in
part (iii) remains outside this result.

Narayanan raises the analogous question of counting critical points
for his four-factor reduction \cite[\S1.6]{nar}. The use of
staircase weights here follows the product-order geometry of
the coherent triangulation in \cite[\S7]{wz}. In our proof the
product of coordinate supports to which the argument is applied
is obtained directly from the $3$-adic contraction equations.

\end{document}